\documentclass[11pt]{article}
\usepackage[letterpaper,top=0.94in,bottom=0.93in,left=1.05in,right=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,xcolor}
\definecolor{ink}{HTML}{182F43}
\definecolor{green}{HTML}{08655F}
\definecolor{muted}{HTML}{425F71}
\definecolor{rulegray}{HTML}{B6C9CF}
\usepackage[hypertexnames=false,colorlinks=true,allcolors=green,pdfauthor={Tom Light},pdftitle={Subquadratic separation of random rotations}]{hyperref}
\makeatletter
\def\ps@paper{%
 \def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\scriptsize\color{muted}Tom Light\hfill Subquadratic separation of random rotations}\vskip4pt
 \color{rulegray}\hrule height .42pt}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\normalfont\small\thepage\hfil}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\calP}{\mathcal P}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\frob}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Res}{Res}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\allowdisplaybreaks[1]
\title{Subquadratic separation of random rotations}
\author{Tom Light}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\color{ink}\bfseries Subquadratic separation of random rotations}\par\vspace{8pt}
{\large Tom Light}
\end{center}
\begin{abstract}
Let $A$ and $B$ be independent Haar rotations in $\mathrm{SO}(3)$.
Almost surely there is a constant $C>0$ such that every nonempty
reduced word of length $n$ in $A$ and $B$ has Frobenius distance at
least $\exp(-Cn^{7/4})$ from the identity. This improves the quadratic
exponent of Kaloshin and Rodnianski for the identity target. The
two-generator Diophantine question of Gamburd, Jakobson and Sarnak
asks for exponent one. More generally, for each $n\ge2$ prescribe a list
of at most $e^{h_n}$ nonzero integer polynomials in $d$ variables
with degree and logarithmic height at most $n$, where
$\log(2n)\le h_n\le n^{d+1}$. At Lebesgue almost every point we obtain
the sharp simultaneous lower bound $\exp(-C n h_n^{d/(d+1)})$
for their absolute values.
A homogeneous resultant bounds a Taylor coefficient of low order
from below. Applying the estimate to traces in three variables
gives the rotation bound.
\end{abstract}

\section{Introduction}\label{intro}
Fix two rotations. How close can a reduced word of length $n$ in
these rotations come to the identity? Let $F_2=\langle a,b\rangle$
be the free group on two letters. Write $|w|$ for the length of the
reduced spelling of $w\in F_2$, in which no letter is adjacent to
its inverse, and $w(A,B)$ for the product obtained by substituting
$A,B$ for $a,b$. Put
\[
 \SO=\{A\in\R^{3\times3}:A^\top A=I_3,\ \det A=1\},\qquad
 \SU=\{A\in\C^{2\times2}:A^* A=I_2,\ \det A=1\}.
\]
Here $I_j$ is the identity matrix of size $j$, $A^*$ is the conjugate
transpose and $\frob{A}=(\tr(A^*A))^{1/2}$, with $\tr A=\sum_i A_{ii}$
for square $A$. For pairs in the same group define
\begin{equation}\label{dist}
 \rho_w(A,B)=
 \begin{cases}
 \frob{w(A,B)-I_3}, & A,B\in\SO,\\
 \min_{\eps\in\{-1,1\}}\frob{w(A,B)-\eps I_2},& A,B\in\SU .
 \end{cases}
\end{equation}
We use Haar probability, the translation-invariant probability
on the group. Gamburd, Jakobson and Sarnak \cite[p.~57, question~(4), and Definition~4.2]{GJS}
ask whether a Haar generic tuple in $\SU$ is Diophantine. For two
generators the desired bound, on the full-measure set of pairs
freely generating a subgroup, is
\begin{equation}\label{target}
 \rho_w(A,B)\ge \exp(-C|w|)\qquad(1\ne w\in F_2),
\end{equation}
where $C$ can depend on the pair. This is the natural scale. For
a free pair, the packing estimate in \cite[(49)]{GJS} gives
$\min_{1\le |w|\le n}\rho_w(A,B)\le 10\cdot 3^{-n/6}$.
In $\SU$ a free pair has no nontrivial word equal to $-I_2$, since the square of a
nontrivial element of $F_2$ is nontrivial by cyclic reduction. Corollary~\ref{rot} also implies freeness
almost surely.

For $\SO$, Kaloshin and Rodnianski \cite[Theorem~1, (4)]{KR} proved
an almost sure lower bound of the form $\exp(-Cn^2)$ for words of
length $n$, even for the distance to any preassigned rotation.
Aka, Breuillard, Rosenzweig and de Saxc\'e \cite[p.~9]{ABRS} discuss
why the usual argument based on a Remez inequality and summation
over words gives the quadratic exponent. For the identity target
we reduce this exponent to $7/4$. The gap to \eqref{target} remains.

\subsection*{The polynomial estimate and its application}
For $X=(X_1,\ldots,X_d)$ and a multi-index $\alpha\in\Z_{\ge0}^d$,
write $X^\alpha=\prod_i X_i^{\alpha_i}$ and $|\alpha|=\sum_i\alpha_i$.
For $P=\sum_\alpha p_\alpha X^\alpha\ne0$ set
\begin{equation}\label{size}
 \deg P=\max_{p_\alpha\ne0}|\alpha|,\quad
 H(P)=\max_\alpha |p_\alpha|,\quad
 \|P\|_1=\sum_\alpha |p_\alpha|,\quad
 \tau(P)=\max\{1,\deg P+\log H(P)\}.
\end{equation}
All logarithms are natural. We set $\|0\|_1=0$ and $\deg 0=-\infty$.

\begin{theorem}\label{metric}
Fix an integer $d\ge1$ and a real $\Lambda\ge1$. For each integer $n\ge2$
fix a real $h_n$ and a set $\calP_n\subset\Z[X_1,\ldots,X_d]\setminus\{0\}$
such that
\begin{equation}\label{budgets}
  \log(2n)\le h_n\le n^{d+1},\qquad
  |\calP_n|\le e^{\Lambda h_n},\qquad \tau(P)\le \Lambda n\quad(P\in\calP_n).
\end{equation}
For Lebesgue almost every $x\in\R^d$ there is a finite $C>0$ such that
\begin{equation}\label{metricbound}
  |P(x)|\ge \exp\big(-C n h_n^{d/(d+1)}\big)
               \qquad(n\ge2,\ P\in\calP_n).
\end{equation}
The constant may depend on $x,d,\Lambda$ and the prescribed sequence
$(h_n,\calP_n)_{n\ge2}$.
\end{theorem}

\begin{corollary}\label{rot}
Let $G\in\{\SO,\SU\}$, and let $A,B$ be independent with Haar
probability on $G$. Almost surely there is a
finite $C=C(A,B)>0$ such that
\begin{equation}\label{rotation}
 \rho_w(A,B)\ge \exp(-Cn^{7/4})
               \qquad(w\in F_2,\ |w|=n\ge1).
\end{equation}
\end{corollary}

The exponent in \eqref{rotation} comes from the three traces
$\tr A,\tr B,\tr(AB)$ of a pair in $\SU$ and its product.
The $4\cdot3^{n-1}$ reduced words of length $n\ge1$ give at most
$8\cdot3^{n-1}$ polynomials after both signs in \eqref{dist} are
included. Section~\ref{words} verifies \eqref{budgets} with $d=3$
and $h_n=n$, so $n h_n^{d/(d+1)}=n^{7/4}$.
Proposition~\ref{opt} shows that \eqref{budgets} alone allows values
this small. It leaves open whether traces of words enjoy a stronger
bound.

\subsection*{How the exponent arises}
For $y=(y_1,\ldots,y_d)$ define the Taylor coefficients by
\begin{equation}\label{taylor}
 P(x+y)=\sum_\alpha P^{[\alpha]}(x)y^\alpha,\qquad
 J_r(P,x)=\max_{|\alpha|<r}|P^{[\alpha]}(x)|.
\end{equation}
For $\tau(P)\le N$, Lemma~\ref{jet} bounds $-\log J_r(P,x)$
by $C_x N(N/r)^d$ at almost every $x$, uniformly over nonzero
integer polynomials and $1\le r\le N$. The proof constructs a basis
of polynomials with small values at $x$ and uses a resultant to
exclude simultaneous smallness of all the coefficients in
\eqref{taylor} of order below $r$. For a prescribed family,
Section~\ref{transfer} bounds $\log(J_r(P,x)/|P(x)|)$ by $C r h_n$
for all sufficiently large $n$. With $N=\lceil \Lambda n\rceil$, the choice
$r=\lceil N h_n^{-1/(d+1)}\rceil$ balances the two bounds.
For words, balancing $n^4/r^3$ and $rn$ gives $r=n^{3/4}$ and
$n^4/r^3=rn=n^{7/4}$ before rounding.

\section{A basis of integer polynomials with small values}\label{basis}

By Mikhailov \cite[Theorem~1, (2)]{Mik}, Lebesgue almost every
$x\in\R^d$ admits $A_x>0$ such that
\begin{equation}\label{type}
 |Q(x)|\ge\exp(-A_x\tau(Q)^{d+1})
       \quad\text{for every }0\ne Q\in\Z[X_1,\ldots,X_d].
\end{equation}
The maximum with $1$ in \eqref{size} covers $Q=\pm1$.
Fix a point satisfying \eqref{type} throughout this section and
the next. Constants in these sections may depend on $d$ and $x$.
Write $M_\ell=\binom{\ell+d}{d}$ for the number of monomials
of total degree at most $\ell$, and $R_x=\max(1,|x_1|,\ldots,|x_d|)$.

\begin{lemma}\label{span}
There are $c,C>0$ such that, for every sufficiently large integer $D$,
the complex vector space of polynomials in $d$ variables of degree
at most $D$ has a basis of integer polynomials $F$ satisfying
\begin{equation}\label{small}
 \|F\|_1\le e^{CD},\qquad |F(x)|\le e^{-cD^{d+1}}.
\end{equation}
\end{lemma}
\begin{proof}
We construct polynomials whose absolute values at $x$ decrease
through a sequence of scales. Rounding in these scales gives small
remainders for the monomials. We then recover the polynomials used
for rounding from a second set of remainders.

\step{Step 1. Construct the scales}
For each positive integer $\ell$, evaluate at $x$ all polynomials of
degree at most $\ell$ with coefficients in
$\{0,\ldots,\lfloor e^\ell\rfloor\}$. By \eqref{type} these values
are distinct. There are $(\lfloor e^\ell\rfloor+1)^{M_\ell}\ge
e^{\ell M_\ell}$ of them, each in $[-M_\ell e^\ell R_x^\ell,
M_\ell e^\ell R_x^\ell]$. Subtract the two polynomials giving the
smallest gap. Their difference $Q_\ell$ satisfies
\begin{equation}\label{gap}
 0<|Q_\ell(x)|\le\frac{2 M_\ell e^\ell R_x^\ell}{e^{\ell M_\ell}-1},
 \qquad \|Q_\ell\|_1\le M_\ell e^\ell .
\end{equation}
Since $M_\ell\ge\ell^d/d!$ and $\tau(Q_\ell)\le2\ell$,
\eqref{gap} and \eqref{type} give $a,b,C_0>0$ such that for all
large $\ell$,
\begin{equation}\label{twosided}
 a\ell^{d+1}\le -\log|Q_\ell(x)|\le b\ell^{d+1},\qquad
 \deg Q_\ell+\log\|Q_\ell\|_1\le C_0\ell.
\end{equation}

For a target $s\ge0$, start with $H=1$ and $u=s$.
While $u>C_1$, take $\ell=\lfloor(u/b)^{1/(d+1)}\rfloor$,
multiply $H$ by $Q_\ell$, and replace $u$ by $u+\log|Q_\ell(x)|$.
Fix $C_1$ large enough that \eqref{twosided} applies and
$\ell\ge (u/b)^{1/(d+1)}/2$ at each step. Then
\[
  \eta u\le -\log|Q_\ell(x)|\le u,\qquad
  \eta=\frac{a}{2^{d+1}b}.
\]
Thus $u$ stays nonnegative, decreases by at least a fraction $\eta$
and reaches $[0,C_1]$ in finitely many steps. The successive choices of $\ell$ satisfy
\[
 \sum_{\rm steps}\ell\le (s/b)^{1/(d+1)}
           \sum_{k=0}^{\infty}(1-\eta)^{k/(d+1)}.
\]
At termination, $s-C_1\le-\log|H(x)|=s-u\le s$.
Set $H_0=1$ and, for $j\ge1$, take $H_j$ to be the product for
$s=j+C_1$. Since $\|PQ\|_1\le\|P\|_1\|Q\|_1$ by convolution of
coefficients, \eqref{twosided} yields
\begin{equation}\label{scales}
 e^{-j-C_1}\le |H_j(x)|\le e^{-j},\qquad
 \deg H_j+\log\|H_j\|_1\le C_2(1+j^{1/(d+1)})\quad(j\ge0).
\end{equation}
Choose $\gamma>0$ with $C_2\gamma^{1/(d+1)}<1/2$ and set
$S=\lfloor\gamma D^{d+1}\rfloor$. For large $D$ the last bound in
\eqref{scales} is at most $D$ for $0\le j\le S$.

\step{Step 2. Approximate each monomial}
For a monomial $M$ of degree at most $D$, set $v_{-1}=M(x)$ and,
for $0\le j\le S$, put
\[
 a_j=\left\lfloor\frac{v_{j-1}}{H_j(x)}+\frac12\right\rfloor,\qquad
 v_j=v_{j-1}-a_jH_j(x),\qquad |v_j|\le |H_j(x)|/2.
\]
Here $|a_0|\le R_x^D+1$ and, by \eqref{scales},
$|a_j|\le\frac12+\frac{|H_{j-1}(x)|}{2|H_j(x)|}\le 1+e^{1+C_1}$
for $j\ge1$. The integer polynomial
$R_M=M-\sum_{j=0}^S a_j H_j$ therefore satisfies
\[
 |R_M(x)|\le e^{-S}/2,\qquad
 \|R_M\|_1\le 1+(R_x^D+1)+S(1+e^{1+C_1})e^D.
\]

\step{Step 3. Recover the polynomials used for rounding}
For $0\le i<S$, start with $v_i=H_i(x)$ and use the same
recursion for $j=i+1,\ldots,S$, denoting the multipliers by
$a_{ij}$. Now $|a_{i,i+1}|\le 1/2+e^{1+C_1}$ by \eqref{scales},
and later multipliers have the bound in Step~2. Set
\[
 L_i=H_i-\sum_{j=i+1}^S a_{ij}H_j\quad(0\le i<S),\qquad L_S=H_S .
\]
Then $|L_i(x)|\le e^{-S}$ and
$\|L_i\|_1\le(1+S(1+e^{1+C_1}))e^D$ for all $i$.
Starting from $H_S=L_S$ and substituting backwards in
$H_i=L_i+\sum_{j>i}a_{ij}H_j$ recovers every $H_i$ in the span
of the $L_i$. Since $M=R_M+\sum_j a_jH_j$, the combined list
spans all monomials. For large $D$ we have $S\ge\gamma D^{d+1}/2$
and $\log(1+S)\le D$, so any basis extracted from this list
satisfies \eqref{small}.
\end{proof}

\section{A lower bound for a Taylor coefficient}\label{resultant}

\begin{lemma}\label{jet}
Suppose that $x$ satisfies \eqref{type}. There exists $C_x>0$ such
that for all integers $1\le r\le N$ and all nonzero integer
polynomials $P$ with $\tau(P)\le N$,
\begin{equation}\label{jetbound}
 J_r(P,x)=\max_{|\alpha|<r}|P^{[\alpha]}(x)|
          \ge\exp\big(-C_x N(N/r)^d\big).
\end{equation}
\end{lemma}
\begin{proof}
We use Lemma~\ref{span} to construct $d$ polynomials whose resultant
with $P$ has modulus at least one. We then bound this resultant
from above in terms of $J_r(P,x)$.

\step{Step 1. Bound the resultant}
For a polynomial $F$ of degree at most $m$ write
$F^{\rm h}_m(X_0,X)=\sum_\alpha f_\alpha X^\alpha X_0^{m-|\alpha|}$
when $F(X)=\sum_\alpha f_\alpha X^\alpha$.
For homogeneous forms $U,V_1,\ldots,V_d$ of degrees $N,D,\ldots,D$
in $(X_0,X)$, with $D\ge1$, let $\Res(U,V_1,\ldots,V_d)$ be
the primitive homogeneous resultant. This is an integer polynomial
in the coefficients that vanishes exactly when the forms have a
common zero in $\C^{d+1}\setminus\{0\}$ \cite[Ch.~3, \S2, Theorem~(2.3)]{CLO}.
We use the dense case of Sombra's estimate \cite[Lemma~1.3]{Som},
\begin{equation}\label{som}
 |\Res(U,V_1,\ldots,V_d)|
 \le \|U\|_1^{D^d}\prod_{i=1}^d \|V_i\|_1^{ND^{d-1}}.
\end{equation}

To verify the normalization in \eqref{som}, use the full supports
$A_m=\{\alpha\in\Z_{\ge0}^d:|\alpha|\le m\}$ in the chart $X_0=1$.
Each contains $0$ and the coordinate vectors $e_1,\ldots,e_d$ of $I_d$.
Thus each difference lattice is $\Z^d$, and every nonempty proper
subfamily of our $d+1$ supports has sum of dimension $d$, at least
the size of that subfamily. The family is essential and the sparse
resultant equals its irreducible eliminant up to sign
\cite[Definition~3.5 and Proposition~3.10]{DS}. The systems with
a common zero having all coordinates nonzero are dense among systems
with a nonzero common zero. Indeed, given such a zero $z$ with
$z_j\ne0$, take $z^{(k)}\to z$ with all coordinates nonzero and
replace each form $F$ of degree $m$ by
\[
       F-F(z^{(k)})X_j^m/(z^{(k)}_j)^m.
\]
The new forms vanish at $z^{(k)}$ and tend to the original forms.
This identifies the eliminant with the primitive homogeneous
resultant up to sign. For $d$ remaining supports of degrees
$m_1,\ldots,m_d$, the mixed volume is the coefficient of
$t_1\cdots t_d$ in $(\sum_i m_i t_i)^d/d!$, the volume of the
sum of their scaled simplices. This coefficient is $\prod_i m_i$,
giving the exponents in \eqref{som}. Zero coefficients are allowed
by continuity.

\step{Step 2. Prove the required order of vanishing}
Suppose that $U(1,x+y)$ has no terms of degree below $r$ in $y$,
and $V_i(1,x)=0$ for each $i$. For arbitrary degree-$D$ forms $W_i$,
we claim
\begin{equation}\label{order}
 t^r\ \text{divides}\ 
     \Res(U,V_1+tW_1,\ldots,V_d+tW_d)\quad\text{in }\C[t].
\end{equation}
First assume that the matrix $L=(\partial_{X_j}V_i(1,x))_{i,j=1}^d$
is invertible. The analytic implicit function theorem gives
$x(t)=x+O(t)$ near $0$ such that
$(V_i+tW_i)(1,x(t))=0$ for all $i$. Since $U(1,x(t))=O(t^r)$,
replacing $U$ by $U-U(1,x(t))X_0^N$ changes the resultant by
$O(t^r)$ by polynomiality in the coefficients. The modified system
has the common zero $(1,x(t))$, so its resultant is zero. This
proves \eqref{order} for invertible $L$.

For arbitrary $L$ replace $V_i$ by
$V_i+u(X_i-x_i X_0)X_0^{D-1}$. The new forms still vanish at
$(1,x)$ and their Jacobian matrix is $L+uI_d$.
Its determinant is monic in $u$, so the preceding argument applies
for all but finitely many $u$. Each coefficient of $t^j$ with $j<r$
in the new resultant is a polynomial in $u$ vanishing at all these
values. It therefore vanishes at $u=0$, which proves \eqref{order}.

\step{Step 3. Choose a nonvanishing specialization}
Take $D=\lceil KN/r\rceil$ with $K\ge1$ large enough for
Lemma~\ref{span}. We fix its final value in Step~4. For the basis
$F_1,\ldots,F_{M_D}$ from that lemma set
\[
 G_i=\sum_{j=1}^{M_D}u_{ij}(F_j)^{\rm h}_D,\qquad
 \mathcal R(u)=\Res(P^{\rm h}_N,G_1,\ldots,G_d).
\]
The coefficients of $\mathcal R$ in the variables $u_{ij}$ are
integers. Homogenization to degree $D$ maps the polynomial space
in Lemma~\ref{span} bijectively onto all degree-$D$ forms.
Choose $y\in\C^d$ with $P(y)\ne0$. The choice
$G_i=(X_i-y_iX_0)^D$ is available and every nonzero common zero
of these $G_i$ is a nonzero multiple of $(1,y)$. Hence $\mathcal R$
is a nonzero polynomial. For any one of its nonzero coefficients
$[u^\nu]\mathcal R$, Cauchy's coefficient formula gives
\[
 1\le |[u^\nu]\mathcal R|\le\max_{|u_{ij}|\le1}|\mathcal R(u)|.
\]
Fix complex $u_{ij}$ attaining this maximum. As $M_D=\binom{D+d}d$
grows polynomially, \eqref{small} gives, for sufficiently large $D$,
\begin{equation}\label{special}
 |\mathcal R(u)|\ge1,\quad
 \|G_i\|_1\le M_D e^{CD}\le e^{C_3D},\quad
 |G_i(1,x)|\le M_D e^{-cD^{d+1}}\le\delta:=e^{-c_3D^{d+1}},
\end{equation}
where we may take $c_3=c/2$.

\step{Step 4. Compare the two estimates}
Put $J=J_r(P,x)$. Since $J\ge|P(x)|>0$ by \eqref{type}, and
\eqref{jetbound} holds when $J\ge1$, assume $0<J<1$. Remove the
terms of degree below $r$ in \eqref{taylor} by setting
\[
 E=J^{-1}\sum_{|\alpha|<r} P^{[\alpha]}(x)
           (X-xX_0)^\alpha X_0^{N-|\alpha|},\qquad U=P^{\rm h}_N-JE.
\]
Then $U(1,x+y)$ has no terms of degree below $r$. The bound
$|P^{[\alpha]}(x)|/J\le1$ in the sum yields
$\|E\|_1\le M_N(1+R_x)^N$, and $\|P^{\rm h}_N\|_1\le M_N e^N$
by \eqref{size}. To make the other forms vanish at $(1,x)$, put
\[
 W_i=\delta^{-1}G_i(1,x)X_0^D,\qquad V_i=G_i-\delta W_i.
\]
Thus $\|W_i\|_1\le1$ by \eqref{special}. Consider
\[
 R(s,t)=\Res(U+sE,V_1+tW_1,\ldots,V_d+tW_d).
\]
For $|s|,|t|\le2$ we have
$\|U+sE\|_1\le M_N(e^N+3(1+R_x)^N)\le e^{C_4N}$ and
$\|V_i+tW_i\|_1\le e^{C_3D}+3\le e^{C_4D}$.
In particular $C_4$ can be fixed independently of $K$.
By \eqref{som},
\[
 |R(s,t)|\le\exp(C_4ND^d+d C_4DND^{d-1})
             =:M=\exp(C_5ND^d),\qquad C_5=(d+1)C_4 .
\]
By \eqref{order}, $R(0,t)/t^r$ extends to a polynomial bounded
by $M/2^r$ on $|t|=2$. On $|s|=2$ the polynomial
$(R(s,\delta)-R(0,\delta))/s$ has modulus at most $M$.
Applying the maximum modulus principle to each quotient gives
\begin{equation}\label{compare}
 1\le |\mathcal R(u)|=|R(J,\delta)|
        \le MJ+M(\delta/2)^r .
\end{equation}
Because $rD\ge KN$, we have
$M\delta^r\le\exp((C_5-c_3K)ND^d)$. Fix $K$ so that
$c_3K\ge C_5+1$ and $D\ge K$ meets all preceding thresholds.
Then $M\delta^r\le1/2$, whence $J\ge 1/(2M)$ by \eqref{compare}.
Since $D\le(K+1)N/r$, this gives \eqref{jetbound} with
$C_x=C_5(K+1)^d+\log 2$.
\end{proof}

\section{From a Taylor coefficient to the value of the polynomial}\label{transfer}

\begin{proof}[Proof of Theorem~\ref{metric}]
Fix an integer $L\ge1$. We work on the cube $[-L,L]^d$ with
Lebesgue measure $\lambda_d$. To pass from \eqref{jetbound} to
\eqref{metricbound}, we bound the growth of the Taylor coefficients
under each differentiation. Write $\partial_i=\partial/\partial X_i$
and $K_1=\Lambda+d+4$. For $P\in\calP_n$, each $\alpha$ for which
$Q=P^{[\alpha]}\ne0$ in \eqref{taylor}, and $1\le i\le d$, let
\[
 E_{n,Q,i}=\{x\in[-L,L]^d:|\partial_i Q(x)|>\Lambda n e^{K_1h_n}|Q(x)|\}.
\]

On a line parallel to $e_i$, denote the restriction by $q(t)$.
A constant restriction, including $q\equiv0$, gives an empty
exceptional set. Otherwise write $q(t)=a\prod_{j=1}^m(t-z_j)$
with $a\ne0$, $z_j\in\C$ counted with multiplicity and $m\le \Lambda n$
by \eqref{budgets}. Outside the intervals of radius $e^{-K_1h_n}$
centered at $\operatorname{Re} z_j$ we have $q(t)\ne0$ and
\[
 \left|\frac{q'(t)}{q(t)}\right|
 =\left|\sum_{j=1}^m\frac1{t-z_j}\right|
 \le m e^{K_1h_n}\le \Lambda n e^{K_1h_n}.
\]
Fubini's theorem now gives
$\lambda_d(E_{n,Q,i})\le 2(2L)^{d-1}\Lambda n e^{-K_1h_n}$.

Let $E_n$ be the union over all these $P,\alpha,i$.
There are at most $M_{\lfloor \Lambda n\rfloor}$ choices of $\alpha$ per
polynomial. Using \eqref{budgets} and $h_n\ge\log(2n)$, we obtain
\begin{align*}
 \lambda_d(E_n)&\le e^{\Lambda h_n}M_{\lfloor \Lambda n\rfloor}\,d\,
                    2(2L)^{d-1}\Lambda n e^{-K_1h_n}\\
 &\le C_{L,\Lambda,d} n^{d+1} e^{-(d+4)h_n}
 \le C_{L,\Lambda,d} n^{-3}.
\end{align*}
The sum over $n$ is finite. By the first Borel--Cantelli lemma,
almost every $x$ in the cube lies outside $E_n$ for all sufficiently
large $n$. At such an $x$, the identity
$\partial_i P^{[\alpha]}=(\alpha_i+1)P^{[\alpha+e_i]}$ from
\eqref{taylor} gives, by $|\alpha|$ successive differentiations,
\begin{equation}\label{grow}
 |P^{[\alpha]}(x)|\le (\Lambda n e^{K_1h_n})^{|\alpha|}|P(x)|
                    \le e^{C_6|\alpha|h_n}|P(x)|.
\end{equation}
The step also holds for an identically zero intermediate polynomial,
whose derivatives vanish. Here one can take $C_6=K_1+1+\log \Lambda$
since $h_n\ge\log(2n)>1$.

Intersect this full-measure set with the one in \eqref{type}. Set
\[
 N=\lceil \Lambda n\rceil,\qquad r=\left\lceil N h_n^{-1/(d+1)}\right\rceil .
\]
The inequalities $1\le h_n\le n^{d+1}\le N^{d+1}$ give
$1\le r\le N$, $N/r\le h_n^{1/(d+1)}$ and
$r\le 2N h_n^{-1/(d+1)}$. Combining \eqref{jetbound} with
\eqref{grow} yields, simultaneously for $P\in\calP_n$,
\[
 -\log|P(x)|\le C_x N(N/r)^d+C_6 r h_n
     \le (C_x+2C_6)(\Lambda+1)n h_n^{d/(d+1)}.
\]
By \eqref{type}, none of the finitely many remaining polynomials
vanishes at $x$. Increase the constant to cover them and take the
countable union of the exceptional sets over $L\ge1$.
\end{proof}

\section{Traces of reduced words}\label{words}

\begin{proof}[Proof of Corollary~\ref{rot}]
We first work with independent Haar matrices $A,B\in\SU$. We show
that the triple of traces of $A,B,AB$ has a density and that each
signed trace difference is a nonzero integer polynomial in this
triple. These two facts allow us to apply Theorem~\ref{metric}.

\step{Step 1. Compute the law of the traces}
Identify the unit quaternions with $\SU$ by
\[
 (c,u)\longmapsto
 \begin{pmatrix}
 c+\mathrm i u_1&u_2+\mathrm i u_3\\
 -u_2+\mathrm i u_3&c-\mathrm i u_1
 \end{pmatrix},\qquad
 c\in\R,\quad u\in\R^3,\quad c^2+u\cdot u=1 .
\]
Indeed, unitarity and determinant one force the second row to be
$(-\overline{b},\overline{a})$ when the first row is $(a,b)$. Matrix multiplication gives
\[
 (c,u)(b,v)=(cb-u\cdot v,cv+bu+u\times v),
 \qquad (c,u)^{-1}=(c,-u).
\]
The scalar part is half the trace. Left and right multiplication
by a unit quaternion are orthogonal maps on $\R^4$, since the
determinant of the displayed matrix is $c^2+u\cdot u$ and
determinants multiply. Thus uniform surface probability on the unit
sphere in $\R^4$ is Haar probability.

Write $A=(\cos\alpha,p\sin\alpha)$ and
$B=(\cos\beta,q\sin\beta)$ with unit vectors $p,q\in\R^3$ and
$\alpha,\beta\in[0,\pi]$. The surface element is proportional to
$\sin^2\alpha\,d\alpha$ times surface area on the unit two-sphere.
Each angle has density $f(t)=(2/\pi)\sin^2 t$ on $[0,\pi]$
since $\int_0^\pi\sin^2 t\,dt=\pi/2$. The two axes are uniform
and independent of each other and of the angles. With $p$ fixed, the area of the strip
$u\le p\cdot q\le v$ is $2\pi(v-u)$ for $-1\le u\le v\le1$.
Hence $s=p\cdot q$ is uniform on $[-1,1]$. Put
\begin{equation}\label{coords}
 \begin{aligned}
 X&=\tr A=2\cos\alpha,\qquad Y=\tr B=2\cos\beta,\\
 Z&=\tr(AB)=2(\cos\alpha\cos\beta-s\sin\alpha\sin\beta).
 \end{aligned}
\end{equation}
On $(0,\pi)^2\times(-1,1)$, $X,Y$ determine $\alpha,\beta$
and then $Z$ determines $s$. The Jacobian matrix is triangular, so
\[
 \left|\det\frac{\partial(X,Y,Z)}{\partial(\alpha,\beta,s)}\right|
 =8\sin^2\alpha\sin^2\beta,\qquad
 \frac{f(\alpha)f(\beta)/2}{8\sin^2\alpha\sin^2\beta}=\frac1{4\pi^2}.
\]
This gives the density on the image, as the boundary has probability zero.

\step{Step 2. Bound the degree and coefficients}
Use $X,Y,Z$ also as indeterminates. Express each partial product
as a linear combination of $I=I_2,A,B,AB$ with coefficients in
$\Z[X,Y,Z]$, starting from $I$. By Cayley--Hamilton,
$A^{-1}=XI-A$, $B^{-1}=YI-B$ and $AB+(AB)^{-1}=ZI$.
Expanding $(AB)^{-1}=(YI-B)(XI-A)$ gives the formula for $BA$
below. Multiplying $AB+(AB)^{-1}=ZI$ on the right by $A$ gives
$ABA=ZA-B^{-1}$. The full update for right multiplication is
\begin{equation}\label{update}
\begin{aligned}
 (I,A,B,AB)A&=(A,\ XA-I,\ (Z-XY)I+YA+XB-AB,\ ZA+B-YI),\\
 (I,A,B,AB)B&=(B,\ AB,\ YB-I,\ YAB-A).
\end{aligned}
\end{equation}
For each entry on the right of \eqref{update}, the four
coefficient norms in \eqref{size} sum to at most $5$. The inverse updates cost at most
$6$, since they subtract one of these entries from $X$ or $Y$
times the corresponding original entry. Thus each letter increases
the degree by at most two and multiplies the sum of the coefficient
norms by at most six. Taking traces replaces $(I,A,B,AB)$ by
$(2,X,Y,Z)$. For every word of length $n$ this constructs an
integer polynomial $T_w$ satisfying
\begin{equation}\label{traceheight}
 \tr w(A,B)=T_w(X,Y,Z),\qquad
 \deg T_w\le2n+1,\qquad \|T_w\|_1\le2\cdot6^n .
\end{equation}

\step{Step 3. Exclude identically vanishing trace differences}
Removing inverse letters at opposite ends conjugates the word and
preserves trace. A nonempty reduced word cannot disappear in this
process, since the last pair removed would have been adjacent
in the original spelling. After the removals, a pure power with
exponent $r\ne0$ has trace $2\cos(r\alpha)$ or $2\cos(r\beta)$,
which varies with the angle. Otherwise, by cyclically permuting
the letters inside the trace, we obtain
\[
 a^{r_1}b^{s_1}\cdots a^{r_k}b^{s_k},
 \qquad k\ge1,\qquad r_j,s_j\in\Z\setminus\{0\}.
\]
Put $P_0=(0,p)$ and $Q_0=(0,q)$, so that $P_0^2=Q_0^2=-I$.
For all integers $r,t$,
\[
 A^r=\cos(r\alpha)I+\sin(r\alpha)P_0,\qquad
 B^t=\cos(t\beta)I+\sin(t\beta)Q_0 .
\]
In the product expansion, remove consecutive equal axes using
their squares. An odd alternating product has trace zero, since
cyclically moving its last factor to the front removes a pair
up to a sign until a single traceless factor remains. An alternating
product of length $2j$ has trace
$2\cos(j\arccos(-s))$, because both $P_0Q_0$ and $Q_0P_0$ have
scalar part $-s$. The polynomials $C_j(u)=\cos(j\arccos u)$ satisfy
$C_0=1$, $C_1=u$ and $C_{j+1}=2uC_j-C_{j-1}$, so $C_j$ has
leading coefficient $2^{j-1}$ for $j\ge1$. Only the term using
all $2k$ axes can therefore contribute to the coefficient of $s^k$.
Under \eqref{coords} this coefficient in the trace equals
\begin{equation}\label{top}
 (-1)^k2^k\prod_{j=1}^k \sin(r_j\alpha)\sin(s_j\beta).
\end{equation}
Choosing $\alpha/\pi$ and $\beta/\pi$ irrational makes \eqref{top}
nonzero. In both the pure and the mixed cases the trace is nonconstant,
so $T_w-2$ and $T_w+2$ are nonzero polynomials.

\step{Step 4. Apply Theorem~\ref{metric} and project to rotations}
For $n\ge2$ take
\[
 \calP_n=\{T_w-2\eps:|w|=n,\ \eps\in\{-1,1\}\}.
\]
There are four choices of the initial letter and three at every
subsequent step. Thus $|\calP_n|\le8\cdot3^{n-1}$. By
\eqref{traceheight}, $\tau(T_w-2\eps)\le 2n+1+\log(2\cdot6^n+2)$.
These verify \eqref{budgets} with $d=3$, $h_n=n$ and $\Lambda=8$. The density in Step~1 transfers
\eqref{metricbound} to the random triple \eqref{coords}. Writing
$w(A,B)=(c,u)$, we have
\begin{equation}\label{tracefrob}
 \rho_w(A,B)^2=4(1-|c|)=2\min_{\eps=\pm1}|T_w(X,Y,Z)-2\eps|.
\end{equation}
This follows by expanding $\frob{w(A,B)-\eps I}^2=4-4\eps c$.
Taking square roots gives \eqref{rotation} for $n\ge2$ in $\SU$.
For $n=1$ the four distances are positive almost surely by the
angle densities, so increasing $C$ covers these words as well.

For a unit quaternion $g=(\cos\theta,p\sin\theta)$, conjugation
$g(0,v)g^{-1}=(0,\varphi(g)v)$ gives
\[
 \varphi(g)v=v\cos(2\theta)+(p\times v)\sin(2\theta)
          +p(p\cdot v)(1-\cos(2\theta)).
\]
This is rotation through $2\theta$ about $p$. Every element of
$\SO$ has an eigenvector of eigenvalue one and acts by a planar
rotation on its orthogonal complement. Thus $\varphi$ is a surjective
homomorphism, and translation invariance implies that $\varphi(A),\varphi(B)$
are independent Haar rotations. For $g=w(A,B)$ with scalar part
$c=\cos\theta$, the trace of $\varphi(g)$ is $1+2\cos(2\theta)$, so
\[
 \frob{\varphi(g)-I_3}^2=6-2\tr\varphi(g)=8(1-c^2)\ge4(1-|c|).
\]
Since $\varphi(g)=w(\varphi(A),\varphi(B))$, \eqref{tracefrob} proves the
claim in $\SO$.
\end{proof}

\section{Sharpness for prescribed families}\label{sharpness}

Theorem~\ref{metric} uses only the degree, height and number of
polynomials. We show that these data permit small values of the
order appearing in \eqref{metricbound} throughout a cube.

\begin{prop}\label{opt}
Fix $d\ge1$ and any sequence $\log(2n)\le h_n\le n^{d+1}$ for
$n\ge2$. There exist nonempty families $\calP_n$ satisfying
\eqref{budgets} with $\Lambda=1$ and a constant $c_d>0$ such that
for every sufficiently large $n$,
\begin{equation}\label{optimal}
 \min_{P\in\calP_n}|P(x)|\le \exp(-c_d n h_n^{d/(d+1)})
                    \qquad\text{for every }x\in[-1,1]^d .
\end{equation}
\end{prop}
\begin{proof}
For each integer $\ell\ge1$ let
$\mathcal Q_\ell=\{0\ne Q\in\Z[X_1,\ldots,X_d]:
\deg Q\le\ell,\ H(Q)\le e^\ell\}$.
Since $M_\ell=\binom{\ell+d}d$, we can fix $C_d\ge1$ so that
\[
 \log|\mathcal Q_\ell|\le M_\ell\log(2e^\ell+1)\le C_d\ell^{d+1},
 \qquad \deg Q+\log\|Q\|_1\le2\ell+\log M_\ell\le C_d\ell.
\]
Choose $a>0$ so that $C_d a^{d+1}\le1$ and $2C_d a\le1$.
For all sufficiently large $n$, put
\[
 \ell=\lfloor a h_n^{1/(d+1)}\rfloor,\qquad
 m=\left\lfloor n/(C_d\ell)\right\rfloor,\qquad
 \calP_n=\{Q^m:Q\in\mathcal Q_\ell\}.
\]
As $h_n\ge\log(2n)$ we have $\ell\to\infty$, and as
$h_n\le n^{d+1}$ we have $\ell\le an$ and $m\ge n/(2C_d\ell)$.
Consequently $|\calP_n|\le e^{h_n}$. Also
$H(Q^m)\le\|Q^m\|_1\le\|Q\|_1^m$ and
$m(\deg Q+\log\|Q\|_1)\le n$, hence $\tau(Q^m)\le n$.
Take $\calP_n=\{1\}$ for the remaining finitely many $n$.

For each $x\in[-1,1]^d$, the spacing argument in \eqref{gap} with
$R_x=1$ gives some $Q\in\mathcal Q_\ell$ with
$|Q(x)|\le\exp(-b_d\ell^{d+1})$ for a constant $b_d>0$ independent
of $x$. If two distinct polynomials have the same value, take
their nonzero difference, which vanishes at $x$. Thus
\[
 |Q(x)^m|\le \exp\big(-b_d n\ell^d/(2C_d)\big).
\]
Using $\ell\ge (a/2) h_n^{1/(d+1)}$ for large $n$ proves
\eqref{optimal}.
\end{proof}

For $d=3$ and $h_n=n$, Proposition~\ref{opt} attains the power $7/4$
by taking large powers of polynomials. The construction supplies
no representation of these powers as $T_w-2\eps$. Establishing
\eqref{target} therefore calls for information about words beyond
the three bounds in \eqref{budgets}.

\medskip
\noindent\textbf{AI disclosure.}
OpenAI's ChatGPT was used extensively to develop the mathematical
argument, write the manuscript and check the proofs.

\end{document}